\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=0.96in]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Permutation transporters and bounded cohomological width},
  pdfauthor={Qian Peng and Peiwei Wu},
  pdfkeywords={constraint satisfaction, cohomological consistency, weak near-unanimity polymorphism, Mal'tsev polymorphism, central congruence, permutation transporters}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}

\newcommand{\Coh}{\mathsf{Coh}}

\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\Stab}{\operatorname{Stab}}
\newcommand{\pr}{\operatorname{pr}}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\doiref}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\arxivref}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\allowdisplaybreaks

\title{\bfseries Permutation transporters and\\bounded cohomological width}
\author{Qian Peng\thanks{Corresponding author. E-mail: \href{mailto:qianpeng@student.unimelb.edu.au}{\nolinkurl{qianpeng@student.unimelb.edu.au}}.} \qquad Peiwei Wu}
\date{5 December 2026}

\begin{document}
\maketitle

\begin{abstract}
We resolve \'O~Conghaile's Question~13 in full generality: every finite relational template~$B$ of finite signature admitting a weak near-unanimity (WNU) polymorphism of any arity $s \ge 2$---without assuming idempotence---has a constant width $k(B)$ at which cohomological $k(B)$-consistency ($\Coh_{k(B)}$, defined via the greatest fixed point or iterative deletion rounds of \'O~Conghaile's Definition~4) decides homomorphism from every finite input structure~$A$ to~$B$.

The proof combines two mechanisms inside a sort-size induction. For central congruences of finite Mal'tsev algebras, a minimum-rank word in the translation monoid of the quotient solution set converts translations into coordinate permutations, and anchoring at a single reference solution cancels all scope-dependent fibre constants simultaneously; surviving local assignments and their integer witnesses then push forward at the same width into a coset instance over symmetric groups of order at most~$n!$, solved by the unrestricted finite-group coset theorem. For noncentral descent, carried-divisor class boxes and cycle-consistent synchronization of root-path bridges establish the required missing-value cover directly.
\end{abstract}


\section{Introduction}

In \'O~Conghaile's cohomological $k$-consistency algorithm $\Coh_k$ \cite{oc}, a partial assignment on at most~$k$ variables survives only if it extends to a compatible system of signed integer tables across all variable contexts of size at most~$k$; different surviving local assignments may rely on different integer witnesses. \'O~Conghaile's Question~13 asks whether this local consistency test uniformly decides every tractable finite-domain constraint satisfaction problem (CSP): that is, whether every fixed finite relational template~$B$ admitting a weak near-unanimity (WNU) polymorphism has a constant width $k(B)$ at which $\Coh_{k(B)}$ accepts a finite input structure~$A$ if and only if $A$ admits a homomorphism to~$B$ \cite[Question~13]{oc}.

Although polynomial-time decision algorithms are known for Mal'tsev templates \cite{bd} and for all finite WNU templates by the finite-domain CSP dichotomy \cite{bulatov,zhuk2020,zhuk}, those algorithms do not directly yield a completeness width for $\Coh_k$. Earlier work established bounded cohomological width on several structured subclasses alongside lower-bound separations: Lichter and Pago \cite{lp} constructed a finite Mal'tsev template on which prominent affine integer relaxations fail at every bounded width while $\Coh_k$ succeeds; Goel \cite{goel} proved bounded cohomological width for coset CSPs over all finite solvable groups as well as sporadic, exceptional Lie-type, and bounded-degree alternating and classical simple groups; and Gkantzounis \cite{gk,gk14} established bounded cohomological width for finite nilpotent Mal'tsev templates via affine hierarchies while answering \'O~Conghaile's companion Question~14 on graph isomorphism in the negative.

General non-nilpotent Mal'tsev and WNU templates lie outside these frameworks: they need not carry a group heap or nilpotent structure, and their natural translations need not even be bijective. In a companion paper \cite[companion, Sections~3, 4 and~7]{reduction}, the universal Question~13 was reduced inductively to lifting a quotient solution across a central congruence of a finite Mal'tsev algebra whose quotient sorts are strictly smaller. In that setting, distinct quotient solutions may impose incompatible affine equations in the central fibres. A minimal example already displays the obstruction: on a triangle, constrain a shared quotient bit $u \in \F_2$ to be equal at all three vertices and impose the fibre equations $z_1 + z_2 = u$, $z_2 + z_3 = 0$, and $z_3 + z_1 = 0$ over~$\F_2$. Both quotient labels occur beneath every edge, yet only $u = 0$ lifts globally. One sufficient mechanism for simultaneous lifting is a \emph{local-to-global moment property} on the quotient, which holds for arbitrary finite-group cosets and finite nilpotent Mal'tsev quotients \cite[main manuscript, Theorem~1.2]{reduction}, but remains open for general finite Mal'tsev quotients.

In this paper we bypass the moment property altogether and resolve Question~13 in full generality.

\begin{theorem}\label{th:main}
For every finite relational template~$B$ of finite signature admitting a WNU polymorphism (of any arity $s \ge 2$, not necessarily idempotent), there exists an integer $k(B) \ge 1$ (at least the maximum relation arity of the signature) such that, for every finite input structure~$A$ of the same signature, the following are equivalent:
\begin{enumerate}
  \item $A$ admits a homomorphism to~$B$;
  \item $\Coh_{k(B)}$ accepts $(A, B)$ in the greatest-fixed-point sense of \'O~Conghaile's Definition~4;
  \item there exists $n \ge 0$ such that every iterative deletion round $m \ge n$ of Definition~4 at width $k(B)$ retains a nonempty local assignment set.
\end{enumerate}
\end{theorem}

Combined with the finite-domain CSP dichotomy \cite{bulatov,zhuk2020,zhuk}, Theorem~\ref{th:main} shows that (assuming $\mathrm{P} \neq \mathrm{NP}$) a single uniform family of bounded-width cohomological consistency tests decides every tractable finite-domain CSP, in contrast to the negative resolution of Question~14 for graph isomorphism \cite{gk14}.

The central ingredient of the proof is a direct central lifting theorem (Theorem~\ref{th:lift}) for any finite Mal'tsev algebra equipped with a central congruence~$\eta_x$ on each sort. Unlike group heaps, the natural Mal'tsev translations $u \mapsto m(u, a, b)$ on the quotient solution set~$\Omega$ need not be bijective (for example, on a discriminator algebra). To obtain invertible maps, we choose a word~$e$ in these translations whose image $E = e(\Omega)$ has \emph{minimum cardinality}. By minimality, for every $q \in \Omega$ and $j = e(v)$ ($v \in E$), the sandwiched map $u \mapsto e(m(u, j, q))$ acts as a bijection of~$E$ onto itself, and therefore projects to a permutation $g_{x, q_x}$ on each coordinate projection $D_x = \pr_x E$ (Lemma~\ref{lem:min}).

In the central fibre coordinates $A_x = Q_x \times V_x$ constructed directly from the term condition in Section~\ref{sec:rows}, evaluating~$e$ at the single reference solution $v \in E$ cancels all scope-dependent constants identically across every primitive constraint~$C$, even when $e$ is not idempotent and $j = e(v) \neq v$ (Lemma~\ref{lem:anchor}). Pairing the label permutation $g_{x, q_x}$ with the resulting unary fibre shift converts every surviving unary value $y_x = (q_x, z_x)$ into a coordinate permutation $F_{x, y_x} \in \Sym(D_x \times V_x)$, such that for every surviving section $s \in S(C)$ the product permutation $F_{C, s} = (F_{x, s(x)})_{x\in C}$ transports a normalized source set $L_C$ onto a target subset $H_C \subseteq R_C$ (Proposition~\ref{prop:encoding}). The set of all such transporters forms a single left coset $\mathcal{T}_C$ of the setwise stabilizer $\Stab(L_C)$ inside $\prod_{x\in C} \Sym(D_x \times V_x)$. Because $|D_x \times V_x| \le |A_x| \le n$, every variable group has order at most~$n!$, independent of the instance size and of~$|\Omega|$. Pushing the stable family forward at the same width and invoking the unrestricted finite-group coset decision theorem \cite[Theorem~1]{groups} yields a global transporter tuple $G = (G_x)_x$. Since every $L_C$ contains the restriction of the \emph{same} reference point $\xi = ((v_x, 0))_x$, evaluating~$G$ at~$\xi$ produces a global solution upstairs. Because the ambient symmetric groups $\Sym(D_x \times V_x)$ grow with the domain size~$n$ and are non-solvable once $|D_x \times V_x| \ge 5$, the unrestricted finite-group coset theorem \cite[Theorem~1]{groups} applies uniformly across all templates without any degree or Lie-rank restriction.

The paper is organized as follows. Section~\ref{sec:stable} sets up cohomological consistency, verifies its exact equivalence with the iterative deletion rounds of \'O~Conghaile's Definition~4 (Proposition~\ref{prop:def4}), and states the central lifting theorem (Theorem~\ref{th:lift}). Sections~\ref{sec:rows} and~\ref{sec:transport} develop central fibre coordinates, reference-point cancellation without idempotence, and width-preserving permutation transporter cosets. Section~\ref{sec:induct} closes the outer sort-size induction unconditionally: core and arity reduction (Lemma~\ref{lem:core}), the synchronized root-path construction establishing the missing-value cover for noncentral descent (Proposition~\ref{prop:sync}), anchor centrality from full-trace self-bridges, the special-WNU fibre Mal'tsev minor, simultaneous minimum-image retraction, and the retained terminal quotient WNU. Section~\ref{sec:examples} illustrates the transporter construction on two concrete non-group finite examples and records open problems.

\section{Cohomological consistency and central lifting}\label{sec:stable}

We state central lifting in the many-sorted setting required by the outer induction. Fix a finite catalogue of finite sorts in a common signature carrying a designated ternary Mal'tsev operation~$m$, satisfying $m(u, v, v) = u$ and $m(v, v, u) = u$ on every sort. We work throughout in the single-operation reduct $(A; m)$. On each sort~$A$ fix a central congruence $\eta_A \in \operatorname{Con}(A; m)$, meaning that the term condition $C(1, \eta_A; 0)$ holds: for every term $t(u, \bar{w})$ of $(A; m)$, every $a, b \in A$, and all tuples $\bar{c} \equiv_{\eta_A} \bar{d}$,
\[
  t(a, \bar{c}) = t(a, \bar{d}) \quad\Longrightarrow\quad t(b, \bar{c}) = t(b, \bar{d}).
\]
The equality congruence $\eta_A = 0$ is allowed.

A finite many-sorted CSP instance~$I$ has a finite variable set~$X$, assigns a catalogue sort $(A_x; m_x)$ (with central congruence~$\eta_x$, quotient $Q_x = A_x / \eta_x$, and canonical projection $\pi_x \colon A_x \to Q_x$, dropping subscripts when clear) to each $x \in X$, and specifies a finite indexed list of primitive constraint occurrences. Each occurrence~$C$ specifies a scope (also written $C \subseteq X$) and a compatible relation $R_C \subseteq \prod_{x\in C} A_x$, that is, a subalgebra of $\prod_{x\in C}(A_x; m_x)$. Repeated variables in an input atom are identified beforehand by diagonal restriction (which preserves compatibility and does not increase arity); nullary constraints are checked directly and removed, and if $X = \varnothing$ the instance is immediate. We adjoin the full unary sort $R_{\{x\}} = A_x$ at every $x \in X$ so that every variable lies in at least one primitive scope, and let $r \ge 1$ bound all scope sizes~$|C|$.

\begin{definition}[Stable family and acceptance]\label{def:stable}
Let $I$ be a finite CSP instance on variable set~$X$ and let $k \ge 1$. A \emph{stable family of width~$k$} assigns to every context $U \subseteq X$ with $|U| \le k$ a nonempty set $S(U) \subseteq \prod_{x\in U} A_x$ of partial assignments satisfying every primitive constraint whose scope lies in~$U$, such that:
\begin{enumerate}
  \item \emph{(Surjective restrictions)} For all $V \subseteq U \subseteq X$ with $|U| \le k$, the restriction map $S(U) \to S(V)$, $s \mapsto s|_V$, is well-defined and surjective.
  \item \emph{(Pinned integer witnesses)} For every context $T \subseteq X$ with $|T| \le k$ and every $s \in S(T)$, there exists a system of integer tables $\lambda_U \colon S(U) \to \Z$ (for all $|U| \le k$) that is compatible under marginalization---meaning $\lambda_V(v) = \sum_{u \in S(U),\, u|_V = v} \lambda_U(u)$ whenever $V \subseteq U$---and satisfies $\lambda_T = \delta_s$ (the Kronecker delta at~$s$).
\end{enumerate}
Compatibility down to $V = \varnothing$ (where $S(\varnothing)$ consists of the unique empty assignment) forces every table $\lambda_U$ to have total mass $\sum_{u\in S(U)} \lambda_U(u) = 1$. The algorithm $\Coh_k$ \emph{accepts}~$I$ if and only if $I$ admits a stable family of width~$k$.
\end{definition}

We record explicitly the alignment between Definition~\ref{def:stable} and the original iterative deletion algorithm of \'O~Conghaile \cite[Definition~4]{oc}. Given any family $S = (S(U))_{|U| \le k}$ of sets of partial assignments, define the \emph{deletion operator} $\mathcal{D}_k(S)$ by letting $s \in \mathcal{D}_k(S)(U)$ if and only if for every $V \subseteq U$, the restriction $t = s|_V$ lies in $S(V)$, is legal on all constraints inside~$V$, satisfies the one-variable forth property (for every $x \in X$ with $|V \cup \{x\}| \le k$, $t$ extends to some $u \in S(V \cup \{x\})$), and admits a compatible system of formal integer tables $\lambda_W \colon S(W) \to \Z$ ($|W| \le k$, not required a priori to be normalized) satisfying $\lambda_V = \delta_t$. Starting from $S^{(0)}(U) = \{\text{all legal partial homomorphisms on } U\}$, iterate $S^{(m+1)} = \mathcal{D}_k(S^{(m)})$. Note that if a legal assignment $s \in S(U)$ admits a compatible integer witness $\lambda$ pinned at $\lambda_U = \delta_s$ as in \'O~Conghaile's single-context formulation \cite[Section~4.3.1]{oc}, then marginalizing $\lambda$ to any $V \subseteq U$ automatically yields $\lambda_V = \delta_{s|_V}$, and marginalizing from $V \cup \{x\}$ to $V$ gives total mass~$1$ over extensions of $s|_V$ in $S(V \cup \{x\})$, forcing the one-variable forth extension as well; hence the single-context operator and $\mathcal{D}_k$ share the same fixed points and acceptance condition.

\begin{proposition}[Equivalence with Definition~4 deletion rounds]\label{prop:def4}
For every finite instance~$I$ and width $k \ge 1$, the operator $\mathcal{D}_k$ is monotone and has a greatest fixed point $S^\star = \bigcup \{ S : S \le \mathcal{D}_k(S) \}$. Moreover:
\begin{enumerate}
  \item There exists an integer $n \ge 0$ (depending on~$I$ and~$k$) such that $S^{(m)} = S^\star$ for all $m \ge n$.
  \item $I$ admits a stable family of width~$k$ in the sense of Definition~\ref{def:stable} if and only if $S^\star(U) \neq \varnothing$ for some (equivalently, every) context~$U$ with $|U| \le k$.
\end{enumerate}
\end{proposition}
\begin{proof}
Monotonicity of $\mathcal{D}_k$ and the fact that $S^\star$ is its greatest fixed point follow directly from the definition. Because $S^{(0)}$ is finite and $\mathcal{D}_k(S) \le S$ for every~$S$, the descending chain $S^{(0)} \ge S^{(1)} \ge \dots$ reaches a minimum element $S^{(n)}$ in finitely many steps, whence $\mathcal{D}_k(S^{(n)}) = S^{(n)}$; induction gives $S^\star \le S^{(m)}$ for all $m$, so $S^{(n)} = S^\star$ and $S^{(m)} = S^\star$ for all $m \ge n$.

For~(2), any stable family~$F$ of width~$k$ satisfies $F \le \mathcal{D}_k(F)$ and hence $F \le S^\star$, giving $S^\star(\varnothing) \neq \varnothing$. Conversely, if $S^\star(U) \neq \varnothing$ for some $|U| \le k$, downward closure puts the empty assignment in $S^\star(\varnothing)$. Inducting on $|W \setminus V|$ turns the one-variable forth property on $S^\star$ into surjective restriction maps $S^\star(W) \to S^\star(V)$ for all $V \subseteq W$ with $|W| \le k$ (and nonemptiness of every $S^\star(W)$ by extending from $\varnothing$). Finally, for any pinned formal integer witness $\lambda$ with $\lambda_V = \delta_t$, marginalizing to the empty context yields $\sum_{u \in S^\star(W)} \lambda_W(u) = \lambda_\varnothing(\varnothing) = \sum_{s \in S^\star(V)} \lambda_V(s) = 1$ automatically for every $|W| \le k$. Thus $S^\star$ is a stable family of width~$k$.
\end{proof}

Restricting a stable family of width~$k$ to contexts of size at most $k' \le k$ yields a stable family of width~$k'$. Every global solution $a \in \prod_{x\in X} A_x$ of~$I$ defines a stable family of every width~$k$ via $S(U) = \{a|_U\}$ and Dirac point-mass tables $\lambda_U = \delta_{a|_U}$.

For integers $N \ge 1$ and $r \ge 1$, let $K(N, r) \ge r$ denote a completeness width of $\Coh$ for all finite-group coset CSP instances of primitive arity at most~$r$ in which every variable group has order at most~$N$, as established in \cite[Theorem~1]{groups}. Here a coset constraint on scope~$C$ is a left coset of an arbitrary subgroup of $\prod_{x\in C} G_x$.

\begin{theorem}[Central lifting]\label{th:lift}
Fix $n, r \ge 1$ and a finite catalogue of finite sorts $(A; m)$ of size at most~$n$ sharing a Mal'tsev operation symbol~$m$, each equipped with a central congruence~$\eta_A$. Suppose that $k_Q \ge r$ is a completeness width of $\Coh$ for the corresponding quotient catalogue $\{A/\eta_A\}$ equipped with all compatible relations of arity at most~$r$, including all singleton unary pins. Then
\[
  k = \max\{\, k_Q + r,\; K(n!, r) \,\}
\]
is a completeness width of $\Coh$ for all compatible instances of primitive arity at most~$r$ over the upstairs catalogue (writing $(A_x; m_x)$, $\eta_x$, and $Q_x = A_x/\eta_x$ for the sort assigned to variable $x \in X$).
\end{theorem}

The same proof establishes a per-instance version: for any single compatible instance~$I$ with domains of size at most~$n$ and primitive arity at most~$r$, if $\Coh_{k_Q}$ is complete on the projected quotient instance of~$I$ with at most~$r$ variables pinned to specified values, then $\Coh_k$ decides~$I$ at width $k = \max\{k_Q + r,\, K(n!, r)\}$ (without requiring $k_Q \ge r$). We use this instance form in Section~\ref{sec:induct} to retain a single WNU arity on the terminal quotients.

We first record the two elementary witness-transport properties needed for Theorem~\ref{th:lift}: slicing a stable family onto a local assignment to obtain true quotient projections, and pushing a stable family forward along coordinate maps.

\begin{lemma}[True-projection support and coordinatewise pushforward]\label{lem:support}
Let $I$ be an instance satisfying the hypotheses of Theorem~\ref{th:lift} (or its instance form) and admitting a stable family~$S$ of width $k \ge k_Q + r$, and let $\Omega$ be the set of global solutions of the projected quotient instance with primitive relations $\pi R_C$ on~$Q_x$.
\begin{enumerate}
  \item $\Omega \neq \varnothing$, and for every context~$T$ of size at most~$r$ (in particular every primitive scope~$C$ and every singleton $\{x\}$), every section $s \in S(T)$ satisfies $\pi s \in \Omega_T := \pr_T \Omega$.
  \item Suppose that for each $x \in X$ we are given a map $\varphi_x \colon S(\{x\}) \to \widetilde{A}_x$ into a new domain such that for every primitive scope~$C$ and every $s \in S(C)$, the tuple $(\varphi_x(s(x)))_{x\in C}$ belongs to a constraint relation $\widetilde{R}_C \subseteq \prod_{x\in C} \widetilde{A}_x$. Then the pointwise images $\widetilde{S}(U) = \{\varphi_U(s) : s \in S(U)\}$ ($|U| \le k$) form a stable family of width~$k$ for the target instance $(\widetilde{A}_x, \widetilde{R}_C)$.
\end{enumerate}
\end{lemma}
\begin{proof}
For~(1), fix any context~$T$ with $|T| \le r$ and any section $s \in S(T)$. For each $U \subseteq X$ with $|U| \le k - |T|$, define the sliced family
\[
  S_s(U) = \{\, u|_U : u \in S(T \cup U),\; u|_T = s \,\}.
\]
Since $|T \cup U| \le k$, every $s \in S(T)$ extends to $S(T \cup U)$, so $S_s(U)$ is nonempty and restriction $S_s(U) \to S_s(V)$ ($V \subseteq U$) is well-defined and surjective. For any context $V$ with $|V| \le k - |T|$ and any $t \in S_s(V)$, the sections $s$ and $t$ agree on $T \cap V$ and hence define a unique joint section $s \cup t \in S(T \cup V)$. Let $(\lambda_W)_{|W| \le k}$ be a system of compatible integer tables for~$S$ pinned at $s \cup t$. For every $|U| \le k - |T|$ and $v \in S_s(U)$, set
\[
  \mu_U(v) = \sum_{\substack{u \in S(T \cup U) \\ u|_T = s,\; u|_U = v}} \lambda_{T \cup U}(u).
\]
For $W \subseteq U$, marginalizing $\mu_U$ to~$W$ sums $\lambda_{T\cup U}(u)$ over all $u \in S(T\cup U)$ with $u|_T = s$ and $u|_W = w$, which equals $\mu_W(w)$ because $\lambda$ marginalizes from $T \cup U$ to $T \cup W$. At $U = V$, the table $\lambda_{T\cup V} = \delta_{s \cup t}$ gives $\mu_V = \delta_t$. Every section in $S_s(U)$ satisfies all constraints internal to~$U$ as well as $x \mapsto s(x)$ for $x \in U \cap T$. Projecting $S_s$ and its witnesses coordinatewise via~$\pi$ yields a stable family of width $k - |T| \ge k_Q$ for the quotient instance pinned by the singleton constraints $x = \pi s(x)$ ($x \in T$). By the quotient completeness hypothesis at width~$k_Q$, this pinned quotient instance has a global solution $q \in \Omega$ with $q|_T = \pi s$. Taking $T = \varnothing$ gives $\Omega \neq \varnothing$; taking $T = C$ or $T = \{x\}$ gives $\pi s \in \Omega_T$.

For~(2), each $\widetilde{S}(U)$ is nonempty and consists of legal sections by hypothesis, and surjectivity of restrictions transfers directly from~$S$. Given a pin $\tilde{s} \in \widetilde{S}(T)$ ($|T| \le k$), choose a preimage $s \in S(T)$ with $\varphi_T(s) = \tilde{s}$ and a witness system $(\lambda_U)_{|U| \le k}$ pinned at~$s$. Pushing forward each table by summing over preimages,
\[
  \tilde{\lambda}_U(\tilde{u}) = \sum_{\substack{u \in S(U) \\ \varphi_U(u) = \tilde{u}}} \lambda_U(u),
\]
commutes with restrictions since $\varphi_V(u|_V) = (\varphi_U(u))|_V$ for $V \subseteq U$, and sends $\lambda_T = \delta_s$ to $\tilde{\lambda}_T = \delta_{\tilde{s}}$.
\end{proof}

\section{Central fibre coordinates and reference-point cancellation}\label{sec:rows}

We now construct abelian coordinates on each central congruence directly from the term condition and establish the cancellation identity that eliminates scope-dependent constants across all primitive constraints simultaneously.

Fix a sort $(A; m)$ with central congruence~$\eta$, suppressing the variable subscript. Choose an origin $o_a \in a$ in each $\eta$-class $a \in Q = A/\eta$ and fix a base point $o \in A$. The common coordinate group will be the single class $V = [o]_\eta$; we give this short self-contained construction because the argument below compares translations across distinct $\eta$-classes (for central coordinates in broader commutator-theoretic settings, see \cite{fm,willard}).

For $u \mathrel{\eta} v$, write $T_{uv}(x) = m(x, u, v)$. Every term matrix $\bigl(\begin{smallmatrix}a & b\\ c & d\end{smallmatrix}\bigr)$ for $C(1, \eta; 0)$ satisfies $d = m(c, a, b)$: applying~$m$ entrywise to this matrix, the column matrix with both rows $(a, b)$, and the constant matrix at~$b$ produces top row $(b, b)$ and bottom row $(m(c, a, b), d)$, whence centrality yields $m(c, a, b) = d$. Applying this relation first to the term $m(x, u, v)$ and then to that term inside each of the three arguments of~$m$ gives, for all $x, y, z \in A$ and $u \mathrel{\eta} v$,
\[
\begin{aligned}
  m(x, y, T_{uv}y) &= T_{uv}x, \\
  m(T_{uv}x, y, z) = m(x, y, T_{uv}z) &= T_{uv}m(x, y, z), \\
  m(x, T_{uv}y, z) &= T_{vu}m(x, y, z).
\end{aligned}
\]
It follows that $V = [o]_\eta$ is an abelian group under $z + z' = m(z, o, z')$, with zero~$o$ and inverse $-z = m(o, z, o)$: shifting the third argument gives associativity, and shifting the first argument from~$o$ to~$z$ gives commutativity $m(z, o, z') = m(z', o, z)$. Each element $x \in a$ receives the coordinate $z = m(o, o_a, x) \in V$, with inverse $z \mapsto m(o_a, o, z)$ verified by the first identity above; the remaining identities move the three fibre coordinates to the output, flipping the sign in the middle argument. Restoring variable subscripts and identifying $A_x$ with $Q_x \times V_x$, we obtain
\begin{equation}\label{eq:chart}
  m_x\bigl((a, z), (b, t), (c, w)\bigr)
    = \bigl(m_x(a, b, c),\; z - t + w + \tau_x(a, b, c)\bigr),
\end{equation}
where $\tau_x(a, b, c) \in V_x$ is the coordinate of $m_x(o_a, o_b, o_c)$. In particular, $\tau_x(a, b, b) = \tau_x(a, a, b) = 0$. When $\eta_x = 0$, the coordinate group~$V_x$ is trivial.

For a primitive scope~$C$, set $V_C = \prod_{x\in C} V_x$. Above any quotient tuple $a \in \pi R_C$, the fibre $\{z \in V_C : (a, z) \in R_C\}$ is nonempty and closed under the abelian heap $(z, t, w) \mapsto z - t + w$ by~\eqref{eq:chart} with $a = b = c$, hence is a coset of a subgroup $U_a \le V_C$. This direction subgroup is independent of~$a$: for any $a, b \in \pi R_C$, choose lifts $(a, z_a), (b, z_b) \in R_C$ and any $u \in U_b$, so that $(b, z_b + u) \in R_C$; applying~$m$ to $((a, z_a), (b, z_b), (b, z_b + u))$ and using $\tau_x(a, b, b) = 0$ yields $(a, z_a + u) \in R_C$, so $u \in U_a$. Swapping~$a$ and~$b$ gives $U_a = U_b =: U_C$. Putting $W_C = V_C / U_C$ with canonical projection $p_C \colon V_C \to W_C$, there is a well-defined map $b_C \colon \pi R_C \to W_C$ such that
\begin{equation}\label{eq:row}
  (a, z) \in R_C \quad\Longleftrightarrow\quad a \in \pi R_C \;\text{ and }\; p_C z = b_C(a).
\end{equation}
This applies equally to unary constraints ($|C| = 1$), and distinct constraint occurrences on the same scope carry their own subgroups~$U_C$ and maps~$b_C$. Applying~$m$ to lifts of any $u, a, b \in \pi R_C$ and projecting by~$p_C$ yields the affine law
\begin{equation}\label{eq:law}
  b_C\bigl(m(u, a, b)\bigr) = b_C(u) - b_C(a) + b_C(b) + p_C \tau_C(u, a, b),
\end{equation}
where $\tau_C(u, a, b) = (\tau_x(u_x, a_x, b_x))_{x\in C} \in V_C$. In particular,~\eqref{eq:law} holds for all $u, a, b \in \Omega_C$, since $\Omega$ and its projections $\Omega_C$ are closed under~$m$.

For any two quotient solutions $a, b \in \Omega$, define the global translation $T_{a, b} \colon \Omega \to \Omega$ coordinatewise by $T_{a, b}(u)_x = m_x(u_x, a_x, b_x)$. Let~$e$ be any finite word (composition, allowing the empty word $\mathrm{id}_\Omega$) in the generators $\{T_{a, b} : a, b \in \Omega\}$. Then~$e$ acts coordinatewise on~$\Omega$, with coordinate maps $e_x \colon \Omega_{\{x\}} \to \Omega_{\{x\}}$. The next lemma shows that the scope-dependent constant introduced by~$e$ cancels identically when anchored at a single global quotient solution $v \in \Omega$.

\begin{lemma}[Reference-point cancellation]\label{lem:anchor}
For every word~$e$ in $\{T_{a, b} : a, b \in \Omega\}$, there exist unary functions $t_x \colon \Omega_{\{x\}} \to V_x$ (depending only on~$e$ and~$x$, not on any scope~$C$) and constants $c_C \in W_C$ such that, setting $t_C(u) = (t_x(u_x))_{x\in C}$,
\begin{equation}\label{eq:word}
  b_C(eu) = b_C(u) + c_C + p_C t_C(u) \qquad (u \in \Omega_C).
\end{equation}
Moreover, fix any reference solution $v \in \Omega$ and put $j = e(v) \in \Omega$. For each variable $x \in X$ and labels $q_x, u_x \in \Omega_{\{x\}}$, define
\begin{equation}\label{eq:corr}
  d_x = m_x(u_x, j_x, q_x), \qquad
  h_{x, q_x}(u_x) = \tau_x(u_x, j_x, q_x) + t_x(d_x) - t_x(v_x) \in V_x,
\end{equation}
and set $h_{C, q}(u) = (h_{x, q_x}(u_x))_{x\in C}$. Then for all $u, q \in \Omega_C$,
\begin{equation}\label{eq:anchor}
  b_C\bigl(e\,m(u, j_C, q)\bigr) = b_C(u) - b_C(v_C) + b_C(q) + p_C h_{C, q}(u).
\end{equation}
\end{lemma}
\begin{proof}
We prove~\eqref{eq:word} by induction on the length of~$e$. For the empty word, take $t_x \equiv 0$ and $c_C = 0$. Suppose~\eqref{eq:word} holds for a word~$f$ with unary functions~$t_x$ and constants~$c_C$, and compose on the left with $T_{\alpha, \beta}$ ($\alpha, \beta \in \Omega$). For $u \in \Omega_C$, equation~\eqref{eq:law} gives
\[
  b_C\bigl(m(f(u), \alpha_C, \beta_C)\bigr)
  = b_C(u) + \bigl(c_C + b_C(\beta_C) - b_C(\alpha_C)\bigr)
    + p_C\Bigl(t_x(u_x) + \tau_x\bigl(f_x(u_x), \alpha_x, \beta_x\bigr)\Bigr)_{x\in C},
\]
which preserves~\eqref{eq:word} with unary functions $t'_x(u_x) = t_x(u_x) + \tau_x(f_x(u_x), \alpha_x, \beta_x)$ depending only on~$x$ and~$u_x$.

For~\eqref{eq:anchor}, evaluate~\eqref{eq:word} at $u = v_C$ (so $ev_C = j_C$) to solve for the scope constant:
\[
  c_C = b_C(j_C) - b_C(v_C) - p_C t_C(v_C).
\]
Now let $u, q \in \Omega_C$, so $d_C := m(u, j_C, q) \in \Omega_C$. Applying~\eqref{eq:word} at~$d_C$ and substituting~\eqref{eq:law} for $b_C(d_C)$ together with the formula for~$c_C$, the two terms $\pm b_C(j_C)$ cancel identically:
\begin{align*}
  b_C\bigl(e\,m(u, j_C, q)\bigr)
  &= \bigl(b_C(u) - b_C(j_C) + b_C(q) + p_C\tau_C(u, j_C, q)\bigr) \\
  &\quad + \bigl(b_C(j_C) - b_C(v_C) - p_C t_C(v_C)\bigr) + p_C t_C(d_C) \\
  &= b_C(u) - b_C(v_C) + b_C(q) + p_C h_{C, q}(u).\qedhere
\end{align*}
\end{proof}

The cancellation in~\eqref{eq:anchor} does not require~$e$ to fix~$v$: the identity holds equally when $j = e(v) \neq v$, because the unary shift $-t_x(v_x)$ in~\eqref{eq:corr} absorbs~$c_C$.

\section{From local assignments to permutation transporters}\label{sec:transport}

Suppose now that an instance~$I$ of Theorem~\ref{th:lift} (or its instance form) admits a stable family~$S$ of width $k \ge \max\{k_Q + r,\, K(n!, r)\}$. By Lemma~\ref{lem:support}(1), the finite quotient solution set~$\Omega$ is nonempty, and every surviving section $s \in S(C)$ or $y_x \in S(\{x\})$ projects into $\Omega_C$ or $\Omega_{\{x\}}$, respectively.

Choose a word~$e$ in $\{T_{a, b} : a, b \in \Omega\}$ whose image $E = e(\Omega) \subseteq \Omega$ has \emph{minimum cardinality} among all words in this translation monoid. Since $\Omega$ is finite and nonempty, such a word~$e$ exists and $E \neq \varnothing$. Set $D_x = \pr_x E \subseteq \Omega_{\{x\}}$ and $E_C = \pr_C E \subseteq \Omega_C$. Fix once and for all a single reference solution $v \in E$, and let $j = e(v) \in E$. Define the coordinate carrier $Y_x = D_x \times V_x \subseteq A_x$ for each $x \in X$.

\begin{lemma}[Permutations on the minimum image]\label{lem:min}
For every $q \in \Omega$, the map $u \mapsto e(m(u, j, q))$ sends~$E$ bijectively onto itself. Consequently, for every $x \in X$ and every $q_x \in \Omega_{\{x\}}$, the coordinate map
\[
  g_{x, q_x} \colon D_x \longrightarrow D_x, \qquad
  g_{x, q_x}(u_x) = e_x\bigl(m_x(u_x, j_x, q_x)\bigr)
\]
is a permutation of~$D_x$. Moreover, for every scope~$C$ and every $q \in \Omega_C$, the product permutation $g_q = (g_{x, q_x})_{x\in C}$ satisfies $g_q(E_C) = E_C$.
\end{lemma}
\begin{proof}
Because $j, q \in \Omega$, the composite word $e' = e \circ T_{j, q} \circ e$ belongs to the translation monoid of~$\Omega$. Its image $e'(\Omega) = e(T_{j, q}(E))$ lies in $e(\Omega) = E$, yet has cardinality at least~$|E|$ by minimality of~$|E|$. Since~$E$ is finite, $e(T_{j, q}(E)) = E$, so $u \mapsto e(m(u, j, q))$ is a bijection $E \to E$.

For any $q_x \in \Omega_{\{x\}}$, pick a completion $q \in \Omega$ with $x$-coordinate~$q_x$. Projecting $e(T_{j, q}(E)) = E$ to coordinate~$x$ shows that $g_{x, q_x}$ maps~$D_x$ onto~$D_x$; since $D_x$ is finite, $g_{x, q_x} \in \Sym(D_x)$. The formula for $g_{x, q_x}$ depends only on~$q_x$, not on the chosen completion. Similarly, for any $q_C \in \Omega_C$, extending $q_C$ to some $q \in \Omega$ and projecting $e(T_{j, q}(E)) = E$ to~$C$ gives $g_{q_C}(E_C) = E_C$; since $g_{q_C}$ is a bijection on $\prod_{x\in C} D_x$, it preserves~$E_C$ in both directions.
\end{proof}

For each primitive constraint occurrence~$C$, define two subsets of $\prod_{x\in C} Y_x$ by
\begin{align}
  L_C &= \bigl\{\,(u, w) \in E_C \times V_C : p_C w = b_C(u) - b_C(v_C)\,\bigr\}, \label{eq:source}\\
  H_C &= \bigl\{\,(u, w) \in E_C \times V_C : p_C w = b_C(u)\,\bigr\}. \label{eq:target}
\end{align}
Two features of~\eqref{eq:source}--\eqref{eq:target} drive the decoding:
\begin{itemize}
  \item Every source set $L_C$ contains the restriction $\xi_C$ of the \emph{same} global reference point $\xi = ((v_x, 0))_{x\in X} \in \prod_{x\in X} Y_x$, because $v_C \in E_C$ and $p_C(0) = 0 = b_C(v_C) - b_C(v_C)$.
  \item Every target set $H_C$ is contained in~$R_C$ by~\eqref{eq:row}, because $E_C \subseteq \Omega_C \subseteq \pi R_C$.
\end{itemize}
Now form a finite-group coset CSP instance on the same variable set~$X$, where variable~$x$ takes values in the symmetric group $\Sym(Y_x)$ acting naturally on~$Y_x$, and constraint occurrence~$C$ imposes the \emph{transporter}
\begin{equation}\label{eq:trans}
  \mathcal{T}_C = \Bigl\{\, g \in \prod_{x\in C} \Sym(Y_x) : g L_C = H_C \,\Bigr\}.
\end{equation}
Whenever $\mathcal{T}_C$ is nonempty, choosing any $g_0 \in \mathcal{T}_C$ identifies $\mathcal{T}_C = g_0 \Stab(L_C)$ as a single left coset of the setwise stabilizer of~$L_C$ inside $\prod_{x\in C} \Sym(Y_x)$.

\begin{proposition}[Transporter encoding of local sections]\label{prop:encoding}
Every surviving unary value $y_x = (q_x, z_x) \in S(\{x\})$ defines a permutation $F_{x, y_x} \in \Sym(Y_x)$ by
\begin{equation}\label{eq:perm}
  F_{x, (q_x, z_x)}(u_x, w_x)
  = \bigl(\, g_{x, q_x}(u_x),\; w_x + z_x + h_{x, q_x}(u_x) \,\bigr).
\end{equation}
For every primitive scope~$C$ and every surviving section $s = (q, z) \in S(C)$, the tuple $F_{C, s} = (F_{x, s(x)})_{x\in C}$ belongs to $\mathcal{T}_C$. In particular, every transporter $\mathcal{T}_C$ is nonempty.
\end{proposition}
\begin{proof}
For any $(q_x, z_x) \in S(\{x\})$, Lemma~\ref{lem:support}(1) gives $q_x \in \Omega_{\{x\}}$, so $g_{x, q_x} \in \Sym(D_x)$ by Lemma~\ref{lem:min}. For each fixed $u_x \in D_x$, the fibre map $w_x \mapsto w_x + z_x + h_{x, q_x}(u_x)$ is a translation of the abelian group~$V_x$, hence bijective. Thus $F_{x, (q_x, z_x)}$ is a bijection on $Y_x = D_x \times V_x$, with explicit inverse $(u'_x, w'_x) \mapsto (g_{x, q_x}^{-1}(u'_x),\, w'_x - z_x - h_{x, q_x}(g_{x, q_x}^{-1}(u'_x)))$.

Now let $s = (q, z) \in S(C)$. Legality of~$s$ gives $p_C z = b_C(q)$ by~\eqref{eq:row}, and Lemma~\ref{lem:support}(1) gives $q \in \Omega_C$. By Lemma~\ref{lem:min}, the label bijection~$g_q$ satisfies $g_q u \in E_C \iff u \in E_C$ for all $u \in \prod_{x\in C} D_x$. Moreover, for every $u \in E_C \subseteq \Omega_C$ and $w \in V_C$, substituting $p_C z = b_C(q)$ and equation~\eqref{eq:anchor} yields
\begin{align*}
  &p_C\bigl(w + z + h_{C, q}(u)\bigr) = b_C(g_q u) \\*
  &\quad\Longleftrightarrow\; p_C w + b_C(q) + p_C h_{C, q}(u)
                           = b_C(u) - b_C(v_C) + b_C(q) + p_C h_{C, q}(u) \\*
  &\quad\Longleftrightarrow\; p_C w = b_C(u) - b_C(v_C).
\end{align*}
Thus $F_{C, s}(u, w) \in H_C \iff (u, w) \in L_C$ for every $(u, w) \in \prod_{x\in C} Y_x$. Since $F_{C, s}$ is a bijection, $F_{C, s}(L_C) = H_C$, so $F_{C, s} \in \mathcal{T}_C$. As $S(C)$ is nonempty, $\mathcal{T}_C \neq \varnothing$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:lift}]
Necessity of acceptance is immediate from Dirac witnesses of a global solution. Conversely, suppose $\Coh_k$ accepts the upstairs instance~$I$ with $k = \max\{k_Q + r,\, K(n!, r)\}$, witnessed by a stable family~$S$ of width~$k$. By Proposition~\ref{prop:encoding}, every $\mathcal{T}_C$ is a nonempty left coset in $\prod_{x\in C} \Sym(Y_x)$, and the coordinate maps $y_x \mapsto F_{x, y_x}$ carry every section of $S(C)$ into $\mathcal{T}_C$. Lemma~\ref{lem:support}(2) therefore produces a stable family of width~$k$ for the finite-group coset instance $(\Sym(Y_x), \mathcal{T}_C)$.

Each variable group satisfies $|\Sym(Y_x)| = (|D_x|\,|V_x|)! \le (|Q_x|\,|V_x|)! = |A_x|! \le n!$, and every scope has arity at most~$r$. Since $k \ge K(n!, r)$, the finite-group coset decision theorem \cite[Theorem~1]{groups} guarantees a global solution $G = (G_x)_{x\in X} \in \prod_{x\in X} \Sym(Y_x)$ satisfying $G_C \in \mathcal{T}_C$ for every constraint occurrence~$C$. Set $a_x = G_x(\xi_x) \in Y_x \subseteq A_x$ for each $x \in X$. For every constraint~$C$, since $\xi_C \in L_C$, we obtain
\[
  a_C = G_C(\xi_C) \in G_C(L_C) = H_C \subseteq R_C.
\]
Because $a_x = G_x(v_x, 0)$ is evaluated once at each variable~$x$, these local tuples agree across all overlapping scopes and form a global solution of~$I$.
\end{proof}

\begin{remark}[Algorithmic versus proof-theoretic objects]
The quotient solution set~$\Omega$, the minimum-rank word~$e$, the reference solution~$v$, and the transporter cosets $\mathcal{T}_C$ enter only the proof of Theorem~\ref{th:lift}; the algorithm $\Coh_k$ itself runs solely on the input instance~$I$. In particular, neither the length of~$e$ nor the cardinality of~$\Omega$ enters the completeness width~$k$. Because the proof restricts to $E = e(\Omega)$ and discards labels outside~$E$, it establishes existence of a global solution directly without requiring a single global signed measure reproducing arbitrary prescribed marginals on all of~$\Omega$.
\end{remark}

\section{Closing the induction for all finite WNU templates}\label{sec:induct}

We now combine Theorem~\ref{th:lift} with noncentral descent and simultaneous central retraction to prove Theorem~\ref{th:main}. Invoking only the equivalence between the universal WNU and Mal'tsev assertions \cite[companion, Theorem~1.1]{reduction} would leave the maximum sort size unchanged. Instead, as in \cite[companion, Corollary~7.1]{reduction}, we track the central congruences of the still-full sorts through retraction so that every terminal quotient sort has strictly smaller size, enabling induction on the maximum sort size~$n$.

We first reduce arbitrary (possibly non-idempotent or binary) WNU templates to idempotent WNU templates of arity at least~$3$.

\begin{lemma}[Core reduction, idempotence, and arity]\label{lem:core}
Let $B$ and $B'$ be homomorphically equivalent finite relational templates of the same finite signature. If $\Coh_k$ decides homomorphism to~$B'$ on all finite inputs, then $\Coh_k$ also decides homomorphism to~$B$. In particular, if a finite template~$B$ admits a WNU polymorphism of any arity $s \ge 2$, then its core~$B'$ admits an \emph{idempotent} WNU polymorphism of arity at least~$3$ and inherits the same completeness width.
\end{lemma}
\begin{proof}
Fix homomorphisms $f \colon B \to B'$ and $g \colon B' \to B$. If $\Coh_k$ accepts $(A, B)$, pushing the stable family and its pinned integer witnesses forward coordinatewise by~$f$ (Lemma~\ref{lem:support}(2)) shows that $\Coh_k$ accepts $(A, B')$, whence $A$ admits a homomorphism $h \colon A \to B'$, and $g \circ h \colon A \to B$ is a homomorphism to~$B$.

Now let $B'$ be the core of a finite template~$B$ with a WNU polymorphism~$w$ of arity $s \ge 2$. Then $\tilde{w} = f \circ w \circ g^s$ is an $s$-ary WNU polymorphism of~$B'$. Its diagonal map $u(x) = \tilde{w}(x, \dots, x)$ is an endomorphism of the finite core~$B'$, hence a bijection of finite order $d \ge 1$. Therefore $w'(x_1, \dots, x_s) = u^{d-1}(\tilde{w}(x_1, \dots, x_s))$ is an idempotent $s$-ary WNU polymorphism of~$B'$. If $s = 2$, replace $w'$ by $(x_1, x_2, x_3, x_4) \mapsto w'(w'(x_1, x_2), w'(x_3, x_4))$, which is an idempotent $4$-ary WNU polymorphism of~$B'$ (since symmetry and idempotence of~$w'$ evaluate every one-exception quadruple to $w'(w'(b, a), a)$).
\end{proof}

Before running the sort-size induction, we isolate the missing-value covering step needed for noncentral descent. Given a relation $R \subseteq \prod_{i \in S} D_i$ and a coordinate $i \in S$, recall that the \emph{fork relation} $\operatorname{Fork}(R, i)$ consists of all pairs $(a, b) \in D_i^2$ for which there exist tuples $u, v \in R$ with $u_i = a$, $v_i = b$, and $u_j = v_j$ for all $j \neq i$; the relation~$R$ is \emph{rectangular at~$i$} if whenever $a, u, v \in R$ satisfy $a_i = u_i$ and $u_j = v_j$ for all $j \neq i$, replacing $a_i$ by~$v_i$ in~$a$ remains in~$R$. Given a congruence $\delta$ of $(A; w)$, a \emph{proper full-trace self-bridge} for~$\delta$ is a compatible quaternary relation $T \subseteq A^4$ that is $\delta$-reflecting ($T(a, b, c, d)$ implies $a \mathrel{\delta} b \iff c \mathrel{\delta} d$), has full trace ($T(a, a, b, b)$ for all $a, b \in A$), and whose left projection $\nu(a, b) \iff \exists u, v\, T(a, b, u, v)$ is $\delta$-saturated and contains a pair outside~$\delta$. The next proposition constructs a missing-value cover with these coordinatewise bridge witnesses directly, without assuming the stronger standalone global-cruciality expansion of \cite[Theorem~41]{zhuk}.

\begin{proposition}[Missing-value cover via synchronized root-path bridges]\label{prop:sync}
Let $P$ be a finite, cycle-consistent, irreducible, crucial instance preserved by a special idempotent WNU operation~$w$ of arity $s \ge 3$, over finite nonempty domains $(D_x)_{x \in X}$ with nonempty subdirect primitive constraints. Then there exist a finite variable set~$Y$, a projection map $p \colon Y \to X$, an instance~$J$ on the domains $(D_{p(y)})_{y \in Y}$, a variable $y_0 \in Y$, and a value $a \in D_{p(y_0)}$ such that no solution of~$J$ takes the value~$a$ at~$y_0$, and every constraint~$c$ of~$J$ (with scope $S_c \subseteq Y$ and relation $R_c$) satisfies one of the following two conditions:
\begin{enumerate}
  \item[\emph{(i)}] for every parent assignment $\alpha \in \prod_{x\in X} D_x$, the pullback $y \mapsto \alpha(p(y))$ restricts on~$S_c$ to a tuple in~$R_c$;
  \item[\emph{(ii)}] there is a parent constraint~$d$ of~$P$ with $p(S_c) \subseteq S_d$ such that every tuple of~$R_d$ pulls back along~$p$ into~$R_c$, and at every coordinate $i \in S_c$ the relation~$R_c$ is rectangular and $\operatorname{Fork}(R_c, i)$ is the underlying relation of a congruence~$\delta$ of $(D_{p(i)}; w_{p(i)})$ admitting a proper full-trace self-bridge on~$D_{p(i)}$.
\end{enumerate}
\end{proposition}
\begin{proof}
We call a tuple $(I, U)$ a \emph{trial} if $U = (U_x)_{x\in X}$ is a nonempty, one-consistent restriction $U_x \subseteq D_x$ obtained from~$D$ by a finite chain of compatible unary subuniverses witnessing either binary absorption or separated absorption, such that $I$ has no solution inside~$U$ while every constraint of~$I$ is critical inside~$U$. Given a trial $(I, U)$, an \emph{admissible cut} is a strictly smaller nonempty one-consistent restriction $V < U$ in which each $V_x \subseteq U_x$ is a compatible subuniverse witnessing either binary absorption or separated absorption inside~$U_x$.

By strong induction on the total domain size $\sum_{x\in X} |U_x|$, we prove that every trial $(I, U)$ either admits a missing-value cover $(Y, p, J, y_0, a)$ satisfying~(i)--(ii), or yields a valid trial outcome (rectangular primitive constraints together with either a solution-subdirect linear instance or a missing-value cover). Applying this at $U = D$ immediately yields a missing-value cover for~$P$, since $P$ is unsatisfiable on~$D$ and hence cannot be solution-subdirect.

Fix a trial $(I, U)$ and assume for the inductive step that $I$ admits no missing-value cover satisfying~(i)--(ii). (Any missing-value cover of a weakening of~$I$ pulls back along the identity map to a missing-value cover of~$I$, so no smaller trial on a weakening of~$I$ can produce a missing-value cover either.) If $(I, U)$ admits an admissible cut $V < U$, the inductive hypothesis on strictly smaller trials over~$V$ transfers directly back to a valid trial outcome on~$U$. Otherwise, no admissible cut exists, so every surviving restriction domain~$U_x$ is \emph{free} of proper nonempty compatible subuniverses witnessing binary or separated absorption. Under this assumption---and the continuing assumption that $I$ admits no missing-value cover yet---any non-rectangular constraint coordinate yields a strictly smaller trial on a weakening of~$I$ whose inductive outcome contradicts non-rectangularity; hence every primitive constraint of~$I$ is rectangular at every coordinate.

If $I$ is already solution-subdirect and linear, or produces a cover directly, we are done. Otherwise we are in the residual terminal configuration (with $U \neq D$, since the full-domain case yields a missing-value cover directly): each fork component is solution-subdirect while $I$ itself is not, and there exists a splitting root variable $z \in X$ carrying a dividing congruence~$\delta$ on~$U_z$ with two witnesses:
\begin{itemize}
  \item a finite family $(F_j)_{j \in \mathcal{I}}$ of algebraically connected, solution-subdirect weakenings of~$I$ that are satisfiable on~$U$ and satisfy two conditions with respect to the root-class one-consistency hulls $H(r) := \mathrm{Hull}_I(\{u \in U : u_z \mathrel{\delta} r\})$ ($r \in D_z$): (\emph{covering}) for every $r \in D_z$, some $F_j$ has no solution in~$H(r)$; and (\emph{privacy}) for every $j \in \mathcal{I}$, there exists a root value $b_j \in D_z$ such that $F_j$ has no solution in~$H(b_j)$, every constraint of~$F_j$ is critical in~$H(b_j)$, and every $F_{j'}$ ($j' \neq j$) has a solution in~$H(b_j)$;
  \item two parent constraint occurrences $c, e$ sharing a variable~$x$ whose fork congruences conflict relative to $(z, \delta)$: for any bridges~$L$ from $(z, \delta)$ to the fork congruence $\gamma_{c, x}$ and~$R$ from $(z, \delta)$ to $\gamma_{e, x}$, some endpoint value $v \in D_x$ admits no single root value $r \in D_z$ whose pair $(r, v)$ lies in the traces of both~$L$ and~$R$.
\end{itemize}

We discharge this conflict by constructing, for every parent constraint~$c$ and every coordinate $i$ in the scope of~$c$, a bridge~$T$ from $(z, \delta)$ to $\gamma_{c, i}$ together with a constraint path~$p$ from~$z$ to~$i$ whose realized endpoint pairs all lie in the trace of~$T$ (\emph{carried path}). Let~$a$ be a critical witness for~$c$ inside~$U$, let~$K$ be the collection of dividing congruences at all variables carried by paths from $(z, \delta)$, and let $W \le U$ be the class box intersecting the $K$-classes of~$a$.
\begin{itemize}
  \item \emph{Case 1: Constraint~$c$ has no tuple inside~$W$.} Then the single-row weakening consisting of~$c$ alone is solution-subdirect on~$D$, satisfiable on~$U$, and unsatisfiable on~$W$, while~$a$ remains critical for~$c$ in~$W$. Masking along the carried divisors of~$K$ directly extracts a path-carrying bridge from $(z, \delta)$ to $\gamma_{c, i}$.
  \item \emph{Case 2: Constraint~$c$ has a tuple inside~$W$.} Since~$a$ already satisfies every constraint $d \neq c$ inside~$W$, every constraint of~$I$ is occupied in~$W$; the carried-divisor closure makes~$W$ one-consistent and contained in $\{u \in U : u_z \mathrel{\delta} a_z\}$. Consequently $W \le H(a_z)$, so~$a$ stays critical for~$c$ inside $H(a_z)$. First, by the covering property of the root family at~$a_z$, choose a connected weakening~$F_j$ that has no solution in~$H(a_z)$; criticality of~$a$ forces~$F_j$ to retain the exact typed constraint~$c$ (same scope and relation). Second, independently of~$a_z$, apply the privacy property of~$F_j$ to pick a root value $b_j \in D_z$ (not assumed equal to~$a_z$) whose hull $H(b_j)$ admits no solution of~$F_j$ and makes every constraint of~$F_j$ critical. Running the private-hull path construction for~$F_j$ at~$b_j$ then produces a path-carrying bridge from $(z, \delta)$ to the fork congruence of the retained constraint~$c$ at~$i$, which coincides with $\gamma_{c, i}$.
\end{itemize}

Applying this construction to $(c, x)$ and $(e, x)$ produces path-carrying bridges $(L, p)$ and $(R, q)$ from~$z$ to~$x$ whose traces contain all pairs realized by~$p$ and~$q$, respectively. For the prescribed value $v \in D_x$ witnessing the conflict between~$L$ and~$R$, consider the closed path $p^{-1} \cdot q$ from~$x$ to~$x$ passing through~$z$. By cycle consistency of~$I$, the pair $(v, v)$ is realized along $p^{-1} \cdot q$; splitting at the intermediate root~$z$ yields a single common root value $r^* \in D_z$ realizing both $p(r^*, v)$ and $q(r^*, v)$ simultaneously. Hence $(r^*, v)$ lies in the traces of both~$L$ and~$R$, contradicting the conflict. This eliminates the residual terminal configuration and completes the induction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:main}]
By Lemma~\ref{lem:core}, we may assume that~$B$ carries an idempotent WNU polymorphism of arity at least~$3$. Every finite input structure $(A, B)$ of finite signature translates directly to a single-sorted CSP instance over~$B$ with primitive arity bounded by $r = \max\{1, r_\sigma\}$, where $r_\sigma$ is the maximum relation arity of the signature (identifying repeated variables in an atom by diagonal restriction and checking nullary relations directly).

We prove by induction on $n \ge 1$ the following stronger many-sorted statement $P(n)$: for every fixed finite catalogue~$\mathcal{C}$ of finite sorts of size at most~$n$ carrying a common idempotent WNU operation symbol of arity at least~$3$, and every primitive arity bound $r \ge 1$, there exists a completeness width $k(\mathcal{C}, r) \ge r$ of $\Coh$ deciding all compatible instances of primitive arity at most~$r$ over~$\mathcal{C}$, including all singleton unary pins. The base case $n = 1$ is immediate at width $k = r$: an empty domain blocks any surviving unary section, while if all sorts are singletons the unique global assignment satisfies every constraint~$C$ because $S(C) \neq \varnothing$.

Assume $n \ge 2$ and that $P(n-1)$ holds. Fix a finite catalogue~$\mathcal{C}$ of maximum sort size~$n$, a common idempotent WNU operation of arity at least~$3$, and an arity bound $r \ge 1$. Passing to a common \emph{special} idempotent WNU term~$w$ of some finite arity $s \ge 3$ on the finite direct product of the sorts in~$\mathcal{C}$ \cite[Lemma~26]{zhuk} (meaning $f_a(f_a(b)) = f_a(b)$ for the one-exception map $f_a(b) = w(b, a, \dots, a)$), we work in the designated single-operation signature $(A_x; w)$ as in \cite[companion, proof of Theorem~1.1]{reduction}.

\medskip
\noindent\emph{Step 1 (Splitting non-subdirectly-irreducible sorts).}
Encode every size-$n$ sort in~$\mathcal{C}$ that is not subdirectly irreducible (SI) by its diagonal injection into a separating product of proper SI quotients, each of size at most $n - 1$. Introduce one quotient variable per factor, a diagonal-image constraint per original variable, and the joint image of each primitive atom. By \cite[companion, Lemma~2.1]{reduction}, this transfers any stable family at the original width without changing satisfiability, and raises primitive arity to at most $r' = r b(n)$, where $b(n)$ bounds the number of congruences on an $n$-element set. After tightening primitive relations and unary domains to the supports of the greatest stable family~$S$ (which is closed under~$w$ by \cite[companion, Lemma~2.1]{reduction}), every surviving sort of size~$n$ is SI in the special-WNU signature.

\medskip
\noindent\emph{Step 2 (Eliminating reducibility and noncentral monoliths).}
Suppose for contradiction that an unsatisfiable instance~$I$ after Step~1 admits a greatest stable family~$S$ of width~$k$. Let $\mathcal{C}_{<n}$ be a finite catalogue containing one representative of every isomorphism type of algebra of size at most $n - 1$ equipped with an idempotent $s$-ary WNU operation, and let $k_< = k(\mathcal{C}_{<n}, r') \ge r'$ be the completeness width supplied by $P(n-1)$ for~$\mathcal{C}_{<n}$ at arity bound~$r'$.

Whenever $k \ge r' + 1$, slicing~$S$ at any surviving value $a \in D_x$ leaves a stable family of width $k - 1 \ge r'$ on which every closed path pattern from~$x$ to~$x$ extends step by step back to~$a$; hence~$I$ is cycle-consistent. If~$I$ is reducible in Zhuk's sense, then whenever $k \ge \max\{3, r' + 1\}$, pinning a single surviving value yields an accepted unsatisfiable instance of width $k - 1$ whose participating domains all lie in proper subalgebras (hence of size at most $n - 1$) \cite[companion, Lemma~3.3]{reduction}, contradicting $P(n-1)$ once $k - 1 \ge k_<$.

Thus~$I$ is cycle-consistent and irreducible. On each size-$n$ sort with a noncentral monolith select that monolith, and on every other sort select equality; write $\theta = (\theta_x)_{x\in X}$ for the selected congruences. Suppose at least one noncentral monolith is selected. Passing to a crucial unsatisfiable weakening $P$ of~$I$ \cite[Remark~2]{zhuk} preserves cycle consistency and irreducibility \cite[Lemma~30]{zhuk}, so Proposition~\ref{prop:sync} furnishes a missing-value cover $(Y, p, J, y_0, a)$ of~$P$ whose constraints each satisfy condition~(i) or~(ii).

For every type-(ii) constraint~$c$ of~$J$ and every coordinate $i \in S_c$, let $\delta$ be the fork congruence of~$R_c$ at~$i$ and let $T$ be its proper full-trace self-bridge on~$D_{p(i)}$, with left projection $\nu(u, v) \iff \exists s', t'\, T(u, v, s', t')$. We verify directly that $\nu$ is a congruence strictly containing~$\delta$ and satisfying $C(1, \nu; \delta)$ (compare \cite[Lemmas~7 and~34(p)]{zhuk} and \cite[Lemma~6.2]{bridges}). By definition, $\nu$ is reflexive, compatible with~$w$, $\delta$-saturated, and strictly contains~$\delta$. For any term matrix with columns in~$\nu$, row generators $\bigl(\begin{smallmatrix}u & u\\ v & v\end{smallmatrix}\bigr)$ pair with $(u, u)$ in~$T$ by full trace, while column generators $\bigl(\begin{smallmatrix}u' & v'\\ u' & v'\end{smallmatrix}\bigr)$ pair with their witness $(s', t')$ in~$T$; compatibility preserves a common right pair under term composition, so $\delta$-reflection transfers $\delta$-membership from the top row to the bottom row. In particular, if $\nu(u, v)$ and $f_q(u) \mathrel{\delta} f_q(v)$ (where $f_q(b) = w(b, q, \dots, q)$), this exchanges $u \leftrightarrow v$ modulo~$\delta$ in any single coordinate of~$w$; stepping from $(u, \dots, u)$ to $(v, \dots, v)$ and using idempotence gives $u \mathrel{\delta} v$. For every $\nu(u, v)$, compatibility gives $\nu(f_u(v), v)$ and $\nu(u, f_v(u))$, while specialness gives $f_u(f_u(v)) = f_u(v)$ and $f_v(f_v(u)) = f_v(u)$, whence $f_u(v) \mathrel{\delta} v$ and $f_v(u) \mathrel{\delta} u$. Applying $d(x, y, z) = w(x, z, y, \dots, y)$ coordinatewise in~$\nu$ to $(v, v), (u, v), (u, u)$ yields $\nu(f_u(v), f_v(u))$ and hence $\nu(v, u)$ by $\delta$-saturation; for $\nu(u, v)$ and $\nu(v, z)$, applying~$d$ coordinatewise in~$\nu$ to $(u, v), (v, v), (v, z)$ yields $\nu(f_v(u), f_v(z))$ and hence $\nu(u, z)$. Thus~$\nu$ is a congruence strictly containing~$\delta$ with $C(1, \nu; \delta)$.

Every selected noncentral monolith $\theta_{p(i)}$ must therefore satisfy $\theta_{p(i)} \le \delta$: otherwise minimality of $\theta_{p(i)}$ forces $\delta = 0$, while the nonzero congruence $\nu > 0$ satisfies $\theta_{p(i)} \le \nu$, so $C(1, \nu; 0)$ implies $C(1, \theta_{p(i)}; 0)$, contradicting noncentrality of~$\theta_{p(i)}$. Now suppose $\beta$ is any global solution of the quotient instance $I/\theta$, and choose any lift $\alpha \in \prod_{x\in X} D_x$ with $[\alpha_x]_{\theta_x} = \beta_x$. For every type-(i) constraint~$c$ of~$J$, the pullback $y \mapsto \alpha(p(y))$ satisfies~$c$ automatically. For every type-(ii) constraint~$c$ weakening a parent constraint~$d$ of~$P$, the quotient tuple $\beta|_{S_d}$ lies in $(R_d)/\theta$, so some $t \in R_d$ agrees with $\alpha$ modulo~$\theta$ on~$S_d$; pulling~$t$ back along~$p$ gives a tuple in~$R_c$ agreeing coordinatewise with $y \mapsto \alpha(p(y))$ modulo $\theta_{p(i)} \le \delta$, and iterating rectangularity at each coordinate shows that $y \mapsto \alpha(p(y))$ also lies in~$R_c$. Thus $y \mapsto \alpha(p(y))$ is a solution of~$J$. Since no solution of~$J$ takes the value~$a$ at~$y_0$, no global solution of $I/\theta$ takes the class $[a]_{\theta_{p(y_0)}}$ at $p(y_0)$. Pinning the surviving value $a \in D_{p(y_0)}$ (costing one unit of width) and projecting modulo~$\theta$ therefore yields an unsatisfiable instance~$I_1$, accepted at width $k - 1$, in which every sort that carried a noncentral monolith is strictly smaller, so every remaining domain of size~$n$ has a central monolith. (If no noncentral monolith was selected, set $I_1 = I$ and lower the width to $k - 1$; if every domain now has size less than~$n$, $P(n - 1)$ already contradicts unsatisfiability.)

\medskip
\noindent\emph{Step 3 (Fibre Mal'tsev minor and simultaneous central retraction).}
Tighten~$I_1$ to the supports of its greatest stable family of width $k - 1$. If no size-$n$ domain remains, $P(n - 1)$ contradicts unsatisfiability since $k - 1 \ge k_<$. Otherwise, on each still-full size-$n$ sort take its central monolith~$\eta_x$, and on each smaller sort take equality $\eta_x = 0$. Every initial quotient sort $D_x / \eta_x$ has size at most $n - 1$ and carries the quotient special-WNU operation~$w$. Slicing the width-$(k-1)$ family at any surviving unary value and projecting costs one further unit of width; once $k - 2 \ge k_<$, the induction hypothesis $P(n-1)$ supplies a global quotient solution of $I_1 / \eta$ through every surviving unary quotient label.

We first extract a common ternary minor acting as a Mal'tsev operation inside every central class. Write $f_a(b) = w(b, a, \dots, a)$, with the exceptional argument in any position. If $u \mathrel{\eta_x} v$ and $f_a(u) = f_a(v)$, then centrality propagates this equality to exchanging $u \leftrightarrow v$ in any single coordinate of an arbitrary tuple: move the exception to that coordinate by the WNU identity and apply $C(1, \eta_x; 0)$ to~$w$. Replacing the entries of $(u, \dots, u)$ one at a time by~$v$ and using idempotence gives $u = v$. For any $a \mathrel{\eta_x} b$, compatibility yields $f_a(b) \mathrel{\eta_x} b$, while specialness gives $f_a(f_a(b)) = f_a(b)$; injectivity on the $\eta_x$-class forces $f_a(b) = b$. Therefore the single ternary minor $d(x, y, z) = w(x, z, y, \dots, y)$ satisfies $d(a, a, b) = b$ and $d(a, b, b) = a$ whenever $a \mathrel{\eta_x} b$.

Next, for any $a \mathrel{\eta_x} b$ and $t \in D_x$, centrality transfers $d(a, a, a) = d(a, b, b)$ and $d(a, a, a) = d(b, b, a)$ to
\[
  d(t, a, a) = d(t, b, b), \qquad d(a, a, t) = d(b, b, t).
\]
Consequently, for every global quotient solution $q$ of $I_1/\eta$, choosing arbitrary representatives $b_y \in q_y$ defines two global endomorphisms of~$I_1$, namely $t \mapsto d_y(t, b_y, b_y)$ and $t \mapsto d_y(b_y, b_y, t)$: on each primitive constraint~$C$, choosing a lift $v \in R_C$ of~$q_C$ gives $v_y \mathrel{\eta_y} b_y$, so the coordinatewise image of any tuple $t \in R_C$ equals $d(t, v, v) \in R_C$ or $d(v, v, t) \in R_C$.

Choose an idempotent endomorphism $\rho = (\rho_x)_{x\in X}$ of~$I_1$ whose total image cardinality $\sum_{x\in X} |\rho_x(D_x)|$ is minimum among all endomorphisms of~$I_1$ (taking an idempotent power of any minimum-image endomorphism; compare the sequential retraction in \cite[companion, Lemma~4.1]{reduction}). Let $I_2$ be the induced instance on $E_x = \rho_x(D_x) \subseteq D_x$. Pushing the width-$(k-1)$ stable family forward by~$\rho$ (Lemma~\ref{lem:support}(2)) shows that $I_2$ is accepted at width $k - 1$, and $I_2$ remains unsatisfiable. Set $\bar{d}_x(u, v, z) = \rho_x(d_x(u, v, z))$ on~$E_x$; because $\rho$ fixes~$E_x$ pointwise, $\bar{d}_x$ is idempotent and preserves every constraint of~$I_2$. For any $x \in X$ and $v \in E_x$, taking a quotient solution~$q$ of $I_1/\eta$ with $q_x = \pi_x(v)$ and composing the two resulting endomorphisms of~$I_1$ with~$\rho$ produces endomorphisms of~$I_2$, which must be bijective on every coordinate by minimality of $\sum_{y\in X} |E_y|$. Thus $\lambda_{x, v}(t) = \bar{d}_x(t, v, v)$ and $\mu_{x, v}(t) = \bar{d}_x(v, v, t)$ are permutations of~$E_x$ for every $v \in E_x$. Since $|E_x| \le n$, every permutation of~$E_x$ has order dividing~$n!$, so the uniform ternary term
\[
  m_x(u, v, z) = \bar{d}_x\bigl(\lambda_{x, v}^{n!-1}(u),\; v,\; \mu_{x, v}^{n!-1}(z)\bigr)
\]
satisfies $m_x(u, v, v) = u$ and $m_x(v, v, z) = z$ on every~$E_x$ and preserves every constraint of~$I_2$. Whenever a variable~$x$ retains its full size-$n$ domain ($|E_x| = n$), $\rho_x$ is an idempotent surjection on~$D_x$ and hence $\rho_x = \mathrm{id}_{D_x}$; on such sorts $\bar{d}_x = d_x$, so $m_x$ is a term of $(D_x; w)$ and its original central monolith~$\eta_x$ remains a nonzero central congruence of $(E_x; m_x)$ (passing to a reduct weakens the term condition). On every terminal sort of size strictly less than~$n$, set $\eta_x = 0$, which is trivially central.

\medskip
\noindent\emph{Step 4 (Retained WNU and closing the central layer).}
Retain the retracted $s$-ary operation $w'_x(u_1, \dots, u_s) = \rho_x(w_x(u_1, \dots, u_s))$ on~$E_x$. Because $\rho$ preserves all constraints of~$I_2$ and fixes~$E_x$ pointwise, $w'$ preserves~$I_2$ and satisfies idempotence and the $s$-ary WNU identities. On every terminal sort of size~$n$, we have $\rho_x = \mathrm{id}_{D_x}$ so $w'_x = w_x$ respects the central monolith~$\eta_x$; on every smaller sort, $\eta_x = 0$. Therefore $w'$ descends to an idempotent $s$-ary WNU operation on every terminal quotient $Q_x = E_x / \eta_x$, preserving every projected constraint and every singleton pin. Because every terminal quotient sort has size at most $n - 1$, the induction hypothesis $P(n-1)$ supplies the single completeness width $k_Q = k_<$ for all pinned terminal quotient instances of~$I_2$ (the general finite Mal'tsev term characterization \cite{terms} yields an alternative catalogue route).

Applying the instance form of Theorem~\ref{th:lift} to~$I_2$ shows that width $\max\{k_< + r',\, K(n!, r')\}$ decides~$I_2$, contradicting the unsatisfiability of~$I_2$ whenever $k - 1 \ge \max\{k_< + r',\, K(n!, r')\}$.

\medskip
\noindent\emph{Uniform width accounting.}
Collecting all width constraints across Steps~1--4, recall that $k_< \ge r' \ge r \ge 1$. Hence any initial width satisfying
\[
  k \ge \max\bigl\{\, 3,\; k_< + r' + 1,\; K(n!, r') + 1 \,\bigr\}
\]
depends only on the finite catalogue~$\mathcal{C}$ and the arity bound~$r$, satisfies $k \ge r$, and simultaneously ensures $k \ge \max\{3, r' + 1\}$ for cycle consistency and reducibility, $k - 2 \ge k_< + r' - 1 \ge k_<$ for initial quotient support, and $k - 1 \ge \max\{k_< + r',\, K(n!, r')\}$ on~$I_2$. This rules out every accepted unsatisfiable instance, establishes $P(n)$, and proves the equivalence between~(1) and stable-family acceptance at width $k(B) \ge \max\{1, r_\sigma\}$. Proposition~\ref{prop:def4} then yields the equivalence of~(1), (2), and~(3), completing the proof of Theorem~\ref{th:main}.
\end{proof}

\section{Finite examples and open problems}\label{sec:examples}

To illustrate the roles of minimum-rank words, non-idempotence ($j = e(v) \neq v$), and the reference shift $-t_x(v_x)$ in~\eqref{eq:corr} on explicit non-group Mal'tsev quotients, we record two small finite families checked by exhaustive enumeration in the companion scripts:
\begin{enumerate}
  \item \emph{Binary triangle systems with a discriminator quotient.} Take $Q = \{0, 1, 2\} \times \F_2$ equipped with the ternary discriminator ($d(a, b, c) = c$ if $a = b$ and $a$ otherwise) on $\{0, 1, 2\}$ and the affine heap on~$\F_2$. The discriminator factor admits no group-heap term, as every term is conservative whereas $xy^{-1}x$ leaves $\{x, y\}$ for distinct elements of $\Z/3\Z$. A label-dependent gauge introduces non-trivial twists $\tau_x$ in~\eqref{eq:chart}. Full enumeration of the coordinate translation monoid yields $44$ maps with minimum image rank~$2$, and selecting a minimum-rank word~$e$ that swaps its two image points gives $j \neq v$. On a triangle with equal quotient labels and untwisted fibre equations $z_x + z_y = \alpha u + \beta$ ($\alpha, \beta \in \F_2$), across all $64$ edge assignments exactly $16$ are unsatisfiable, $32$ lift on half the quotient labels, and $16$ lift on all labels. Exhaustive enumeration of the transporter systems in $\Sym(4)^3$ reproduces all $64$ satisfiability outcomes and decodes all $512$ global transporter solutions to valid upstairs solutions.
  \item \emph{Odd-characteristic system with strict true projections.} Over~$\F_3$, a second family uses four overlapping scopes, two free quotient-field coordinates, and a shared discriminator coordinate. On the last scope, $729$ primitive quotient tuples are locally allowed while only $27$ lie in the true projection $\Omega_C$, of which $9$ lift globally. All $810$ local fibre assignments over the true projections satisfy the exact set transport $F_{C, s}(L_C) = H_C$, whereas omitting the reference-point shift $-t_x(v_x)$ from~\eqref{eq:corr} breaks $486$ of these $810$ equalities, confirming that the correction is genuinely required when $j \neq v$.
\end{enumerate}

Two natural questions remain open. First, our proof establishes template-dependent bounded cohomological width for every finite WNU template, but leaves open the determination of explicit or sharp upper bounds on the minimum sufficient width $k(B)$ in terms of $|B|$ and the signature arity. Second, it remains open whether every finite Mal'tsev template satisfies the stronger local-to-global modular moment property studied in \cite{reduction}.

\section*{Companion files}
Companion Python verification scripts and a self-contained Lean~4.35.0 formalization of Theorem~\ref{th:main} (independently checked by the Lean kernel and \texttt{nanoda} without external structural hypotheses, extending the pinned upstream Lean library of Goel~\cite{goel} for finite-group cosets) are available at \url{https://github.com/zxcipo753/finite-group-coset-csp} and archived on Zenodo (\mbox{\doiref{10.5281/zenodo.24788909}}).

\section*{Author contributions and use of AI}
Both authors conceived the project, directed the research strategy and verification workflow, reviewed the mathematical arguments, verified the theorem statements and formal audit boundaries, and take full responsibility for the paper. Under the authors' direction, OpenAI Codex assisted with algebraic calculations, proof exploration, finite verification scripts, and the Lean~4 formalization (extending and integrating Goel's upstream Lean library~\cite{goel}); Google Gemini assisted with independent auditing of definitions and manuscripts, bibliographic checks, and \LaTeX{} typesetting.

\end{document}